\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\title{A sharp factor of two for plug-in estimation\\on an affine Hilbert strip}
\author{PeiFeng Zeng}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
The midpoint of a line segment need not map to the midpoint of its image under a convex functional. We give a two-dimensional example in which the unique minimax reconstruction of a signal, followed by evaluation of the maximum of three linear functionals, incurs exactly twice the minimax error for the scalar target. This attains the general bound for feasible reconstructions even on a strip whose center line does not pass through the origin. We also describe all minimax scalar estimators for this family.
\end{abstract}

\section{The strip and its image}
Foucart found plug-in estimation optimal in every numerical test of a Hilbert space approximability model \cite[\S3.3, remark after (13)]{Foucart}. We show that this observation, not stated there as a theorem, does not hold in general.

Fix $-1<g<0$. In the Euclidean plane observe only the first coordinate of a signal in the strip
\[
 K_g=\{(t,u)\in\R^2:|u-g|\le1\},\qquad \Lambda(t,u)=t.
\]
This is the unit neighborhood of the affine line $(0,g)+V$, where $V=\R\times\{0\}$. The shift lies outside $V$, at distance $|g|<1$ from it. The target itself has no shift:
\[
 Q(t,u)=\max\{t,-t,u\}=\max\{|t|,u\}.
\]
For any scalar estimator $T:\R\to\R$, write
\[
 E_g(T)=\sup_{(t,u)\in K_g}|T(t)-Q(t,u)|,\qquad E_g^*=\inf_T E_g(T).
\]
Both $T$ and the reconstruction $\Delta:\R\to\R^2$ are arbitrary maps. Errors may be infinite.

\begin{theorem}
The unique minimax reconstruction of the signal in Euclidean norm is $\Delta(t)=(t,g)$. With $a=1+g$, the plug-in rule $P=Q\circ\Delta$ satisfies
\[
 E_g(P)=a=2E_g^*>0.
\]
\end{theorem}
\begin{proof}
At each $t$, the squared distances from $(x,y)$ to the endpoints $(t,g\pm1)$ average to $1+(x-t)^2+(y-g)^2$. Only $(t,g)$ can therefore have worst-case error at most one, and it does, since the entire segment lies within distance one of its midpoint.

Since $g<0$, the plug-in rule returns $P(t)=|t|$. As $u$ runs from $g-1$ to $a$, the target runs through precisely the interval
\[
 I_t=[|t|,\max\{|t|,a\}].
\]
The signal midpoint thus maps to the left endpoint of $I_t$. The largest interval width is $a$, attained at $t=0$, so the plug-in error is $a$. Taking the midpoint of each $I_t$ instead gives error at most $a/2$. At observation zero, the signals $(0,0)$ and $(0,a)$ give target values $0$ and $a$. Any single answer has error at least $a/2$ on one of them.
\end{proof}

\section{What the worst-case criterion leaves free}
The midpoint $M(t)=(|t|+\max\{|t|,a\})/2$ is uniquely optimal at each fixed observation. Global minimax optimality is less restrictive: $T$ is minimax if and only if
\[
 \max\{|t|,a\}-a/2\le T(t)\le |t|+a/2\qquad(t\in\R).
\]
Indeed, these inequalities say exactly that both endpoints of $I_t$ lie within $a/2$ of $T(t)$. For example, $T_*(t)=|t|+a/2$ is also minimax. When $|t|\ge a$ the target is known exactly, yet $T_*$ still incurs error $a/2$, whereas $M$ incurs none.

The general factor-two bound for a reconstruction that selects a feasible signal for each observation is classical \cite[\S1, p.~2]{Foucart}. To see this, let $f$ be feasible, let $y=\Lambda f$, and suppose $\Delta(y)$ is feasible with the same observation. For every scalar estimator $T$ with worst-case error $E(T)$,
\[
 |Q(\Delta(y))-Q(f)|\le |Q(\Delta(y))-T(y)|+|T(y)-Q(f)|\le 2E(T).
\]
Taking the supremum over $f$ and then the infimum over $T$ proves the bound. The strip attains it even though $\Delta$ is itself the unique optimal signal reconstruction. At $g=-1/2$, the two errors are $1/2$ and $1/4$.

\section*{Research and verification disclosures}
\small
\paragraph{MathSeed development status.}
MathSeed 0.1.2 recovers linear functionals of polynomial coefficients under periodic interference. It searches for a shortest feasible observation window and generates exact rational certificates and Lean proofs for individual instances. Its main audit covers 451 declarations in 59 Lean modules on window minimality, minimax error and certificate validity. The proofs concern mathematical models, not the Python implementation end to end. The next question is when reordering periods or merging repeated phase blocks preserves certificates. The strip example was developed separately, not generated by MathSeed.

\paragraph{Formal scope.}
In MathSeed-Envelope, Lean 4 checked 43 theorems and 17 definitions in six modules. \texttt{Sharp.lean} proves the two error thresholds and the general bound. Starting from Euclidean distance, \texttt{StripReview.lean} independently verifies both thresholds, uniqueness of the reconstruction, and the characterization of all minimax scalar rules. The formal statements use finite error bounds rather than extended real suprema.

\paragraph{AI assistance and review.}
AI systems helped find the example, develop and formalize the proofs, and write the paper. GPT-6.3 Astra contributed a separate mathematical check and a draft. No human has verified the manuscript. No systematic novelty check was performed. We make no claim of priority.

\noindent\small This manuscript is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.
\end{document}